\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}

\newcommand{\tr}{\operatorname{tr}}

\title{\Large\bfseries Edge Counts Determine Every Two-Step Graphon:\\[0.3em]
\large Size Forcing, Block Extraction, and Scalar Compression}

\author{Tuomas Peronvuo\\
\small Independent Researcher\\
\small \href{https://orcid.org/0009-0003-1626-3614}{https://orcid.org/0009-0003-1626-3614}}

\date{December 21, 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
Let $X_n$ be the number of edges in a sample of $n$ vertices from a graphon. We prove that the distributions of $X_n$ determine every two-step graphon among \textbf{all} graphons, up to weak isomorphism. The same holds for finite and certain countable step graphons in which every between-block probability lies strictly below the larger of the two within-block probabilities, or for their complements. There is no bound on the number of blocks and no genericity requirement on their masses. In fact one specified scalar expectation per sample size along any unbounded sequence suffices. For each fixed distinguishable pair the discrepancy of these scalars has a nonzero leading inverse power.

The key is to prove that an arbitrary competing kernel must have a genuine block. We first read the largest constant square and its multiplicity from the ordinary edge generating functions. We then extract the mean deficit to that square and prove that the mean describes the entire row there. The second step uses the second-order term of a product on the square. It is necessary to separate this term from configurations with different numbers of vertices outside the square, even when they have the same first-order exponent. We do so by a local identity of distributions. Exactly the same observations then give a problem on the remaining space, with the relation to the deleted square retained as a color.
\end{abstract}

\section{Statement}

A graphon $W$ is a symmetric measurable function $[0,1]^2\to[0,1]$, up to null sets. In $G(n,W)$ take $n$ independent uniform points $x_i$ and, conditionally, independent edges of probabilities $W(x_i,x_j)$ for $i<j$. Write $X_n(W)=|E(G(n,W))|$. We use equality of all finite sample laws as the definition of weak isomorphism. We will in fact obtain matching measurable partitions with the same masses and entries. Call $W$ \textbf{size-forced} if equality in law of $X_n$ for every $n$ forces weak isomorphism to $W$.

\begin{theorem}\label{thm:1}
Every graphon with at most two steps is size-forced. This includes arbitrary real entries in $[0,1]$ and arbitrary step masses. The other graphon need not be a step graphon.
\end{theorem}

\begin{theorem}\label{thm:2}
Suppose $W$ has a partition into finitely or countably many sets of positive masses $a_i$, covering up to null sets, with entries $w_{ij}$ on block rectangles. Suppose, possibly after replacing $W$ by $1-W$, that
\begin{equation}\label{eq:1}
w_{ij}<\max(w_{ii},w_{jj})\qquad (i\ne j).
\end{equation}
In the countably infinite case assume also that for each $i$:
\begin{itemize}
\item the row $\{w_{ij}:j\ne i\}$ takes finitely many values,
\item only finitely many $j$ have $w_{jj}>w_{ii}$.
\end{itemize}
Then $W$ is size-forced. More precisely, every competitor with the same edge-count laws has a partition with the prescribed masses and entries, up to a common relabeling.
\end{theorem}

For two steps of diagonal entries $a,b$ and cross entry $c$, either $c<\max(a,b)$ or $c>\min(a,b)$, unless all three are equal. The second inequality gives \eqref{eq:1} for the complement. The equal case is one step. Theorem~\ref{thm:2} therefore implies Theorem~\ref{thm:1}. Section~\ref{sec:3.1} also gives a direct proof of the two-step case. We can complement both kernels since $X_n(1-W)$ has the law of $\binom n2-X_n(W)$.

\paragraph{Examples.} In any finite dimension one can choose all diagonal entries equal to $p>0$, all off-diagonal entries independently anywhere in $[0,p)$, and all positive masses. Arbitrarily many tied largest blocks are allowed. A countable union of disjoint cliques of arbitrary positive masses summing to one also satisfies the hypotheses. A further finite example is any positive semidefinite step matrix after merging identical rows. By the Gram representation, equality of a cross entry to the larger squared norm would require equal vectors. Positive semidefiniteness is unnecessary for \eqref{eq:1}.

\begin{theorem}\label{thm:3}
Fix an irrational $\tau>2$. For the conclusions of Theorems~\ref{thm:1} and \ref{thm:2}, equality of the following \textbf{one number} for each $n$ in any unbounded set suffices:
\begin{equation}\label{eq:2}
s_n(W)=\E(1-n^{-\tau})^{X_n(W)},\qquad n\ge 2.
\end{equation}
In fact, for any two graphons either their edge-count laws coincide for every size or there are $r\ge 1$, $2\le v\le 2r$ and $c\ne 0$ such that
\begin{equation}\label{eq:3}
s_n(W)-s_n(U)\sim c\,n^{v-\tau r}.
\end{equation}
Consequently the uniqueness assertion is unchanged by errors smaller than every inverse power along the observed orders. The exponent in \eqref{eq:3} can depend on the pair.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:3} given Theorem~\ref{thm:2}]
Let $p_r(n)=\E\binom{X_n}{r}$. Choosing $r$ edges by the set of vertices they use shows that $p_r(n)$ is a linear combination of $\binom nv$ for $2\le v\le 2r$ when $r\ge 1$. The coefficients sum the probabilities that specified edges are present, over all $r$-edge graphs with no isolated vertices on that vertex set. In particular these are polynomial identities at all nonnegative integers. The full family gives the probability generating polynomials by expansion at $1$. Distinct edge-count laws therefore give a nonzero polynomial difference for at least one $r$.

Expand \eqref{eq:2} in these polynomials with factors $(-n^{-\tau})^r$. Truncating before any fixed order $J$ costs at most
\[
\sum_{r\ge J}\frac{(n^{2-\tau}/2)^r}{r!} = O_J(n^{-(\tau-2)J}).
\]
Use the highest nonzero degree $v$ of each polynomial difference. The exponents $\tau r-v$ are distinct for distinct $r$ and tend to infinity. The least is attained uniquely. Take $J$ large enough to put the tail strictly below it. This proves \eqref{eq:3}.
\end{proof}

The statistic in \eqref{eq:2} can be computed from the edge count alone. It is also the probability that independent retention of each observed edge with probability $n^{-\tau}$ leaves no edge. No latent names, repeated draws from a realized finite graph, or access to incidences are required. Theorem~\ref{thm:3} gives no uniform noise tolerance over all possible pairs. Section~\ref{sec:9} gives a separate uniform statement for a fixed target and fixed reconstruction tolerance.

\paragraph{Relation to the question of S\'os.}
S\'os asked whether every graphon is size-forced. Cooley, Kang and Pikhurko~\cite{CKP22} prove results including a three-dimensional family of two-step examples and recover the independence ratio from empty-sample probabilities. Theorem~\ref{thm:1} addresses the whole two-step case. For instance, within-block values $3/4$ and $3/8$, cross value $1/2$ and first mass $3/8$ give a nonregular example with neither diagonal equal to zero or one. We do not settle the question for every graphon. For example, the matrix with diagonal $1/2$ and three cross entries $1/4,1/2,3/4$ satisfies neither orientation of \eqref{eq:1}. Failure of our hypothesis is not evidence of failure of size forcing.

The shorter proof of Theorem~\ref{thm:1} uses Sections~\ref{sec:2}--\ref{sec:3.1} and the finite argument in Section~\ref{sec:8}. The latter does not use any of Sections~\ref{sec:2}--\ref{sec:7}.

\section{The observable and its extremal scale}\label{sec:2}

It will be useful to compare \textbf{finite sums} of observations on finite measure spaces. The spaces throughout can be taken to be measurable subsets of $[0,1]$ with a finite measure absolutely continuous with respect to Lebesgue measure. Zero-mass spaces are allowed. Every kernel is symmetric and takes values in $[0,1]$. Equalities of sets and functions are understood modulo null sets. For a finite measure $\mu$ and kernel $U$ define
\begin{equation}\label{eq:4}
Z_n(U,\mu;R,t)=\int\prod_{i<j} K_t(x_i,x_j)\,d\mu^n,\qquad
K_t=1+t(U-R),\quad 0<t<1/2,\quad 0\le R\le 1.
\end{equation}
Set $Z_0=1$, including for the empty space. For probability measures this is $(1-tR)^{\binom n2}\E(1+t/(1-tR))^{X_n}$. In all cases it is a polynomial in $t$. Equality of sums at a fixed $R$ throughout an interval implies equality at any other $R'$ since
\[
1+t(U-R')=(1+t(R-R'))\left(1+\frac{t}{1+t(R-R')}(U-R)\right).
\]
For each $n$ the outside factor is common to the sum. We can first use small $t$ and then polynomial continuation. The same reasoning permits complementation.

Fix $R$. Write $D=U-R$. We use the inequality
\begin{equation}\label{eq:5}
\int D(x,y)f(x)f(y)\,d\mu(x)\,d\mu(y)\le 0
\end{equation}
for every probability density $f$ relative to $\mu$. It holds when $U\le R$. In the proof the targets will have this pointwise bound, but competitors may initially take larger values.

\begin{lemma}\label{lem:4}
If $Z_n(U,\mu;R,t)$ grows at most exponentially in $n$ for every fixed sufficiently small $t>0$, then \eqref{eq:5} holds. A set $A$ of positive measure with $U=R$ a.e.\ on $A^2$ will be called an $R$-clique. Under \eqref{eq:5}, almost every row in any $R$-clique is at most $R$ a.e.\ on the whole space. Put
\[
B=\{x:\mu\{y:U(x,y)>R\}>0\}.
\]
For almost every tuple, writing $N_B=\#\{i:x_i\in B\}$ and $S_j=\sum_{i<i'}D(x_i,x_{i'})^j$ for $j=1,2$,
\begin{equation}\label{eq:6}
S_1\le R N_B/2,\qquad
\prod_{i<i'}K_t(x_i,x_{i'})\le \exp\{tR N_B/2-t^2 S_2/4\}.
\end{equation}
\end{lemma}

\begin{proof}
For a bounded probability density, Jensen's inequality under its product law gives
\[
\log Z_n\ge \binom n2\int \log(1+tD)\, f\otimes f\,d\mu^2 - n\int f\log f\,d\mu.
\]
After division by $\binom n2$, passage to the large-size limit, division by $t$ and $t\downarrow 0$, this gives \eqref{eq:5}. Truncation and normalization extend it to all densities. Perturb a density supported on any positive-measure subset of $A$ toward any other density. The right derivative of the quadratic expression in \eqref{eq:5} is nonpositive at zero. Thus $D$ integrates nonpositively on every rectangle in $A\times\Omega$, and is nonpositive there almost everywhere by differentiation.

To bound $S_1$ first use the density assigning equal mass to the dyadic cells of the sampled points, counting repetitions and distributing mass proportionally to $\mu$ in each cell. The sum of the off-diagonal cell averages of $D$ over ordered indices is at most $Rn$ since each of the $n$ same-index terms is at least $-R$. Refine the partition and use martingale convergence on the product space for every distinct pair of sample indices. This gives $S_1\le Rn/2$ on almost every tuple and simultaneously on all its subtuples. Apply it to the indices in $B$. Every other pair contributes nonpositively. The last bound follows from $\log(1+u)\le u-u^2/4$ for $|u|\le 1/2$.
\end{proof}

\section{Finding the square in an unrestricted kernel}\label{sec:3}

Write $\alpha$ for the supremum of the masses of $R$-cliques, or zero if none exist.

\begin{lemma}\label{lem:5}
Under \eqref{eq:5}, for every fixed $0<t<1/2$,
\begin{equation}\label{eq:7}
\lim_n Z_n^{1/n}=\alpha.
\end{equation}
Positive $\alpha$ is attained. If the maximum cliques comprise a finite list up to null sets and $\alpha>0$, then for each $0<\eta<1$ the integral restricted to tuples placing at most $(1-\eta)n$ points in each maximum clique has
\begin{equation}\label{eq:8}
\limsup_n (Z_n^{\mathrm{far}})^{1/n}\le\beta_\eta<\alpha.
\end{equation}
The same $\beta_\eta$ works for each fixed $t$. No interchange of a supremum over $t$ with the limit in $n$ is intended.
\end{lemma}

\begin{proof}
Write $M=\mu(\Omega)>0$ (the zero case is immediate) and use entropy $H(f)=\int f\log f\,d\mu$ for probability densities. The lower bound is $-\log M$. For any symmetric event $E_n$ of the indicated form, possibly the whole space, take a subsequence on which the restricted integral has $n$th root $b_n\to b>0$. By \eqref{eq:6} the roots are bounded. Put probability $P_n$ on the tuples by dividing the restricted integrand times $\mu^n$ by $b_n^n$. Its entropy relative to $\mu^n$, denoted by $H_n$, satisfies
\begin{equation}\label{eq:9}
\frac{H_n}{n}+\frac{t^2}{4n}\E_{P_n} S_2 \le -\log b_n+\frac{tR}{2}P_n(X_1\in B),
\end{equation}
where $X_i$ here denote sampled points. This follows by taking the logarithm of the density on its support. Since $H_n\ge -n\log M$, exchangeability gives $\E_{P_n}D(X_1,X_2)^2=O_t(1/n)$.

We give details of passing to a single density, because weak convergence of points alone would not allow evaluation of a merely measurable kernel. Let $f_j$ be the conditional density relative to $\mu$ of the next point given the first $j$ and put $h_j=\E H(f_j)$ for $0\le j<n$. The entropy chain rule gives $\sum h_j=H_n$. For $0\le j\le n-2$, exchangeability gives
\[
h_{j+1}-h_j=I(X_{j+1};X_{j+2}\mid X_1,\ldots,X_j)\ge 0.
\]
Indeed, condition on the past and take the relative entropy of the conditional pair against its two conditional marginals, both of density $f_j$. Expanding the logarithm proves the identity. Normalizing $\mu$ to a probability shifts each $h_j$ by the same constant. All these quantities are finite since the joint density is bounded for each fixed $n$.

Let $J$ be independent uniform on $0,\ldots,m-1$ with $m=\lfloor\sqrt n\rfloor$. Monotonicity gives $\E H(f_J)\le H_n/n$. Also $h_m=O(1)$ by the sum bound and $h_j\ge -\log M$ for large $n$. Thus the mean of the displayed mutual informations is $O(1/m)$. By Pinsker's inequality and Cauchy--Schwarz, the average distance of the conditional pair from the product of its marginals is $O(n^{-1/4})$. Testing by $D^2\in[0,1]$ yields
\[
\E\, Q(f_J)=O_t(n^{-1/4}),\qquad Q(f)=\int D^2 f\otimes f\,d\mu^2.
\]
For each constrained clique $A$, $f_J$ puts mass at most $(1-\eta)n/(n-m)$ on $A$ almost surely. This follows by taking the conditional expected fraction of the remaining points in $A$. Also $\E\int_B f_J\,d\mu=P_n(X_1\in B)$.

By averaging and \eqref{eq:9} there is a deterministic choice $g_n$ of these densities with the constraints just given and
\[
H(g_n)-\frac{tR}{2}\int_B g_n\,d\mu+n^{1/8} Q(g_n) \le -\log b_n+o(1).
\]
Hence $H(g_n)$ is bounded above and $Q(g_n)\to 0$. Pass to a weak $L^1(\mu)$ subsequential limit $g$. Here we use the elementary entropy criterion for uniform integrability and the Dunford--Pettis theorem. More explicitly, $x\log x$ is bounded below and grows faster than $x$, so its integral bound controls the large-density tails. The product densities have entropy $2H(g_n)$ and are uniformly integrable as well. They converge weakly to $g\otimes g$, since their integrals on rectangles converge, finite rectangle sums approximate bounded functions in measure with uniformly bounded approximants, and uniform integrability controls the error. Entropy is weakly lower semicontinuous, for example by its representation as the supremum over bounded $u$ of $\int(uf-e^{u-1})\,d\mu$.

It follows that $Q(g)=0$. Thus $C=\{g>0\}$ is an $R$-clique. By Lemma~\ref{lem:4}, $\int_B g\,d\mu=0$, so $H(g)\le -\log b$. Jensen's inequality gives
\begin{equation}\label{eq:10}
b\le e^{-H(g)}\le\mu(C)\le\alpha.
\end{equation}
Every clique of mass $a$ contributes $a^n$ to $Z_n$. This proves \eqref{eq:7} and attainment when $\alpha>0$.

With the constraints, $g$ puts mass at most $1-\eta$ on each maximum clique. The supremum of $e^{-H(g)}$ over probability densities of zero $Q$ satisfying these constraints is strictly less than $\alpha$, interpreting an empty supremum here as zero. Otherwise the same compactness argument attains $\alpha$, and \eqref{eq:10} forces $C$ to be a maximum clique carrying all the probability. This proves \eqref{eq:8} with a bound independent of $t$.
\end{proof}

\subsection{A direct proof for two steps}\label{sec:3.1}

Theorem~\ref{thm:1} has a shorter proof using only Lemmas~\ref{lem:4}--\ref{lem:5} and, for the regular tie, the independent argument of Section~\ref{sec:8}. It avoids distributions and color variables.

For a one-step target of value $R$, \eqref{eq:4} is one. Lemmas~\ref{lem:4}--\ref{lem:5} give an $R$-clique of full mass. For a nonconstant two-step target use the orientation in Section~1. Denote the maximal diagonal by $R$, the cross value by $R-d_0$ with $d_0>0$, and choose a largest step of diagonal $R$. Write $\alpha$ for its mass. If there are two such largest steps they have equal masses and equal diagonal entries, so the kernel is regular and Theorem~\ref{thm:10} below applies. Thus suppose there is a unique largest such step.

The competitor satisfies \eqref{eq:5} since the target integrand in \eqref{eq:4} is at most one. By \eqref{eq:7} it has a maximum $R$-clique $A$ of mass $\alpha$. For any selected maximum clique on either side define
\[
h_y(x)=R-U(x,y),\quad d(y)=\E_A h_y,\quad
b_k(y)=\E_A\prod_{i=1}^k(1-t h_{y_i}),
\]
where $x$ is sampled uniformly in the clique and $y_i$ are outsiders. We have $0\le h_y\le 1$. The contribution from precisely $k$ outsiders is
\[
\binom nk \int_{(A^c)^k}(\alpha b_k)^{n-k}\prod_{i<j}K_t(y_i,y_j)\,d\mu^k.
\]
For the target, $b_k=(1-td_0)^k$. Two different competing maxima would give asymptotically at least $2\alpha^n$ from the union of their pure tuples. The first estimate below gives target asymptotic $\alpha^n$, so the competing maximum is unique as well.

Here are the tail estimates used in this argument. Rate means absolute $n$th-root $\limsup$. For the target, the sum for $k\ge m$ has rate at most $\alpha(1-td_0)^m$ for $m=1,2$ and all sufficiently small fixed $t>0$. Indeed in $\eta n\le k\le n$ use \eqref{eq:8} with fixed $\eta$ and the unique maximum. In $1/t\le k<\eta n$ use $b_k\le e^{-d_0}$, the bound $e^{k/4}$ for the outside product and $\sum_{k\le\eta n}\binom nk\le(n+1)e^{nH_2(\eta)}$, with $H_2$ as in Section~\ref{sec:4}. The middle-range rate is at most $\alpha e^{H_2(\eta)}(e^{1/4}/\alpha)^\eta(e^{-d_0})^{1-\eta}$. Choosing $\eta$ small yields a fixed rate gap below $\alpha$, independent of fixed $t$. In $m\le k<1/t$ there are only finitely many $k$ at fixed $t$, and the claimed rate follows directly. Both fixed gaps are strictly below the claimed rate after shrinking $t$.

Subtracting $\alpha^n$ from both sides leaves only nonnegative contributions. The one-outsider term on the competing side now forces $d(y)\ge d_0$ almost everywhere, since a positive-mass set with $d\le d_0-\epsilon$ would violate the target bound for $m=1$. With this lower bound, H\"older and the chord bound give $b_k\le 1-d_0(1-(1-t)^k)$ for $k\ge 1$. On the competing side the sum for $k\ge 2$ therefore has rate \textbf{strictly below} $\alpha(1-td_0)$ for sufficiently small fixed $t$. Use the same three ranges, shrinking $\eta$ if needed, replacing $e^{-d_0}$ by $1-d_0(1-e^{-1})$ in the middle one and observing the strict inequality at each fixed $k\ge 2$ in the short range. The far estimate is available since uniqueness has already been proved.

Divide the observations after subtraction by $n[\alpha(1-td_0)]^{n-1}$. On the target side the limit is $1-\alpha$. On the competing side dominated convergence gives precisely the mass of outsiders with $d=d_0$. Since this exhausts the outside mass, $d=d_0$ almost everywhere. Thus the one-outsider terms agree exactly. Subtract them too. The target bound for $m=2$ and strict positivity of $K_t$ force $b_2\le(1-td_0)^2$ for almost every competing pair. Expanding yields
\[
\E_A[(h_y-d_0)(h_{y'}-d_0)]\le 0.
\]
Integrating over $E^2$ for each measurable set of outsiders $E$ shows that the squared norm of $\int_E(h_y-d_0)\,d\mu(y)$ is zero. Hence the entire cross rectangle is constant with the required value.

It remains to identify the restriction to $A^c$. In the above formula each $b_k$ now agrees and is constant. The term $k=n$ is the observation on $A^c$ with coefficient one, and the others use only smaller orders there. Triangular induction gives equality of the restricted observations at all orders. Normalize by the common outside mass and recenter at the remaining diagonal. The one-step argument gives equality on this last square. This proves Theorem~\ref{thm:1}. \hfill$\square$

\section{Multiplicity and the gap to outsiders}\label{sec:4}

We state the one-step argument for finite families. Each member has a strictly positive coefficient $c_U$, its own space and measure, and kernel $U$. Repeated members are counted with multiplicity. Suppose the sums $\sum_U c_U Z_n(U,\mu;R,t)$ on two sides are equal for all $n,t$. In this section the following hypotheses are imposed on the \textbf{target side}.
\begin{enumerate}
\item All target members satisfy \eqref{eq:5}. The largest mass $\alpha$ of an $R$-clique over that family is positive.
\item There are finitely many attaining cliques. Each is a block of identical rows. More precisely, for each such $A$ and almost every $y$ outside it, $R-U(x,y)$ is constant in $x\in A$ almost everywhere, taking values in a finite set of strictly positive numbers.
\end{enumerate}

The competitor side consists of arbitrary kernels as in Section~\ref{sec:2}. By \eqref{eq:6} the target sum is at most exponential. Positivity, Lemma~\ref{lem:4} and Lemma~\ref{lem:5} show that \eqref{eq:5} holds on the other side and that the largest clique mass is the same. In the rest of the proof a \textbf{maximum clique} means one of mass $\alpha$ across its own family.

For each such $A$, set
\begin{equation}\label{eq:11}
h_y(x)=R-U(x,y),\quad d(y)=\E_A h_y,\quad
b_k(t;y)=\E_A\prod_{i=1}^k(1-t h_{y_i}),\qquad b_0=1,
\end{equation}
where $\E_A$ uses $\mu|_A/\alpha$ and each $y_i$ is outside. Lemma~\ref{lem:4} gives $0\le h_y\le 1$. Write $P_k(t;y)=\prod_{i<j} K_t(y_i,y_j)$. The contribution from precisely $k$ points outside this specified square is
\begin{equation}\label{eq:12}
\binom nk\int_{(A^c)^k}(\alpha b_k(t;y))^{n-k} P_k(t;y)\,d\mu^k(y).
\end{equation}
This is obtained by integrating the points of $A$ first. We have $P_k\le e^{tRk/2}$ by \eqref{eq:6} and $b_k\le 1-t\max_i d(y_i)$ for $k\ge 1$.

\begin{lemma}\label{lem:6}
On either side there are finitely many maximum cliques, and
\begin{equation}\label{eq:13}
\sum_U c_U Z_n = q\alpha^n+O_t((\alpha-\epsilon_t)^n),\qquad
q=\sum_{(U,A)}c_U,\quad \epsilon_t>0,
\end{equation}
where the sum is over maximum cliques. The two values of $q$ agree. On the competitor side too there is a $\delta>0$ such that $d(y)\ge\delta$ almost everywhere outside every maximum clique.
\end{lemma}

\begin{proof}
First work on the target side. Pure tuples in each maximum clique have mass $\alpha^n$, and intersections of two different maximum cliques in the same member have mass strictly below $\alpha$. For fixed $t$, tuples with $1\le k\le\eta n$ outsiders in \eqref{eq:12} have an exponential loss for $\eta$ sufficiently small. Indeed with the target lower bound $\delta$ on $d$ and $C=\max_U\max(1,\mu(\Omega)/\alpha)$, their sum for each fixed $A$, divided by $\alpha^n$, is at most
\[
(n+1)\left[e^{H_2(\eta)}(Ce^{1/4})^\eta(1-t\delta)^{1-\eta}\right]^n,\qquad
H_2(u)=-u\log u-(1-u)\log(1-u)
\]
for $0<\eta<1/2$. Here and below the inequality $\binom nk\le e^{nH_2(k/n)}$ follows from the binomial theorem. Use \eqref{eq:8} on the rest, and \eqref{eq:7} for members with smaller maximum mass. This proves \eqref{eq:13} on the target side. If there are no outsiders the associated integrals simply vanish.

On the competitor side, any finite sublist of distinct maximum cliques in one member contributes at least the union of its pure tuples. Pairwise intersections cost exponentially less. By \eqref{eq:13} and positivity, the sublist length times the member's coefficient is at most the target $q$. Hence there are only finitely many maximum cliques.

The next point is that a cloud of vertices of very small positive deficit cannot supply a missing multiple of $\alpha^n$. For one such clique put $F(u)=\mu\{y\notin A:d(y)\le u\}$. By \eqref{eq:12} for $k=1$,
\[
\limsup_n\frac n\alpha \int_{A^c}(1-td(y))^{n-1}\,d\mu(y) \le q/c_U.
\]
For fixed $t$ take $n=\lfloor 1/(tu)\rfloor$ as $u\downarrow 0$. This gives $\limsup_{u\downarrow 0}F(u)/u\le e\alpha t q/c_U$. The right side tends to zero with $t$. Thus $F(u)=o(u)$.

Now hold $t$ fixed. For sufficiently small $u_0>0$ we have $F(u)\le\xi u$ for $0\le u\le u_0$, where $\xi$ can be chosen arbitrarily small. For $1\le k\le\eta n$ and $\eta<1/2$, restrict \eqref{eq:12} to $m_y=\max_i d(y_i)\le u_0$. With $a=tn/2$, the integral of $e^{-a m_y}$ there is at most
\[
\int_0^\infty a e^{-au} F(\min(u,u_0))^k\,du \le k!(\xi/a)^k.
\]
For each fixed $k$ it is $o(a^{-k})$ by changing variables to $au$ and using $F(u)=o(u)$. After normalization by $\alpha^n$ the full bound for this part is $(2e^{1/4}\xi/(\alpha t))^k$. Make the base less than one and use dominated convergence in $k$. The complementary part $m_y>u_0$ costs exponentially less by the preceding binomial bound with $u_0$ replacing $\delta$, shrinking $\eta$ if needed. Lemma~\ref{lem:5} controls the far tuples. Hence the limit of the competitor sum divided by $\alpha^n$ is exactly its own weighted count of maximum cliques, proving equality of $q$.

Finally subtract the actual unions of pure tuples on the competitor side. By the equality just proved, \eqref{eq:13} and the finite intersection bounds, the remaining nonnegative integral is exponentially smaller than $\alpha^n$. A one-outsider tuple at $A$ can belong to another pure maximum clique $A'$ only when its $n-1$ inside points lie in $A\cap A'$. The integral of those tuples is at most $n\mu(\Omega)\mu(A\cap A')^{n-1}$ since the integrand on the pure tuple is one. Thus \eqref{eq:12} for $k=1$ has rate strictly below $\alpha$. If arbitrarily small deficits had positive mass, its rate would be $\alpha$ by the lower bound on each such set. This proves the claimed gap by finiteness.
\end{proof}

\section{Separating different numbers of outsiders}\label{sec:5}

Use a common $0<\delta\le 1$ from Lemma~\ref{lem:6} on both sides. For fixed $t$ let $\sigma_{k,t}$ be the positive measure obtained by summing, over maximum cliques with the coefficient of their member, the pushforwards of $P_k(t;y)\,d\mu^k(y)$ on $(A^c)^k$ by $x=\alpha b_k(t;y)$. Thus $\sigma_{0,t}=q\delta_\alpha$, with $\delta_\alpha$ a point mass. Write $\Delta$ for the competitor measure minus the target measure. Use also the image measures $\nu_{k,t}$ under
\[
z=\frac{1-x/\alpha}{t}=\frac{1-b_k}{t}.
\]
Their supports are nonnegative. Let $\partial$ denote distributional differentiation in the displayed variable.

\begin{lemma}\label{lem:7}
Given $L>0$, there is an integer $K$, which can be increased arbitrarily, such that for every sufficiently small fixed $t>0$
\begin{equation}\label{eq:14}
\sum_{k=0}^K\frac{1}{k!(\alpha t)^k}\partial^k\Delta\nu_{k,t}=0 \quad\text{on }(-\infty,L).
\end{equation}
If terms below $p$ agree there, we may replace the orders of the remaining derivatives by $k-p$ without changing their coefficients.
\end{lemma}

\begin{proof}
By H\"older's inequality and the chord bound for the convex function $u\mapsto(1-tu)^k$ on $[0,1]$,
\begin{equation}\label{eq:15}
b_k\le\prod_{i=1}^k(\E_A(1-th_{y_i})^k)^{1/k}
\le 1-\delta(1-(1-t)^k)
\le 1-\lambda\min(tk,1),\qquad \lambda=\delta(1-e^{-1}).
\end{equation}
Choose $\eta\in(0,1/2)$ so that $e^{H_2(\eta)}(Ce^{1/4})^\eta(1-\lambda)^{1-\eta}<1$, with $C$ now over both families. For $1/t\le k\le\eta n$ the binomial bound in Lemma~\ref{lem:6} gives an exponential rate strictly below $\alpha$, with a fixed gap. The far restriction has such a gap by \eqref{eq:8}, as do entire members with smaller clique mass by \eqref{eq:7}. The gaps in these rate bounds are independent of fixed $t$. Choose $K$ so $\lambda(K+1)>L$. At fixed $t$ the remaining orders $K<k<1/t$ form a finite list with individual rates at most $\alpha(1-\lambda t k)<\alpha(1-tL)$.

Thus for all sufficiently small fixed $t$ only the neighborhoods with $k\le K$ need be retained at rates above $\alpha(1-tL)$. Their possible multiple counting costs less than this rate. Indeed at least $n-2K$ vertices would lie in an intersection of two distinct maximum cliques of the same member. On doubly counted tuples \eqref{eq:6} bounds the integrand by $e^{tR K/2}$, since at least $n-K$ points belong to the first clique and are good. The choice of the exceptions costs a polynomial in $n$ and the intersection mass is strictly below $\alpha$. For a null intersection the event has zero measure at $n>2K$. All strict bounds here are on $\limsup$ of absolute $n$th roots, with $t$ held fixed before taking this limit.

By \eqref{eq:12} and equality of the two observations, it follows that
\begin{equation}\label{eq:16}
\limsup_n\left|\sum_{k=0}^K\binom nk\int x^{n-k}\,d\Delta\sigma_{k,t}(x)\right|^{1/n}<\alpha(1-tL).
\end{equation}
For $n\ge K$ the sum inside is the $n$th moment of the compact distribution $\mathcal D=\sum_{k=0}^K(-1)^k\partial^k\Delta\sigma_{k,t}/k!$. Its support is in $[0,\alpha]$. If the moments of such a distribution have absolute root $\limsup$ below $b$, the distribution vanishes on $(b,\infty)$. Indeed its Cauchy transform $\langle\mathcal D,(w-x)^{-1}\rangle$ has the moment expansion at infinity. That series gives a single analytic continuation on $|w|>b$, agreeing with the transform in the upper and lower portions by the identity theorem. The difference of the lower and upper boundary values divided by $2\pi i$ tends to $\mathcal D$ in distributions by the Poisson kernel approximation, valid also after finitely many derivatives. On $(b,\infty)$ the difference is zero.

Apply this to \eqref{eq:16} and test in the variable $z$. The reversal of orientation cancels $(-1)^k$, giving \eqref{eq:14}. After the terms below $p$ vanish, the proposed $p$-fold primitive has zero $p$th derivative. It is a polynomial of degree less than $p$ there, and vanishes on $z<0$, hence is zero.
\end{proof}

The rate variable has the following useful bound, uniform over the outside points:
\begin{equation}\label{eq:17}
0\le \sum_{i=1}^k d(y_i)-z\le\binom k2 t.
\end{equation}
For fixed $x\in A$ this follows from the first two inclusion-exclusion bounds for the union of independent events of probabilities $t h_{y_i}(x)$. Average and divide by $t$. These auxiliary inequalities change no sampling law.

\section{The mean profile forces an actual block}\label{sec:6}

\begin{lemma}\label{lem:8}
In Section~\ref{sec:4} the pooled one-outsider measures agree exactly, and every maximum clique on the competing side is a block of identical rows. Its deficits to outside vertices take values in the finite target set, up to null sets.
\end{lemma}

\begin{proof}
Take $L=4$ and $K\ge 3$ from Lemma~\ref{lem:7}, keeping this finite $K$ fixed as $t\downarrow 0$. At $k=1$ the coordinate $z=d(y)$ and $P_1=1$, so $\nu_{1,t}=\nu_1$ is independent of $t$. The term of order zero cancels by Lemma~\ref{lem:6}. After one integration of \eqref{eq:14}, $\Delta\nu_1$ is a linear combination of \textbf{positive-order derivatives} of the terms with $k\ge 2$.

Let $\mathcal P$ be the finite set of positive one-outsider deficits actually charged by the target. Prove agreement of $\nu_1$ on $(-\infty,a)$ in successive increments of $\delta/2$, starting at $a=\delta$. Assume agreement up to $a$ and consider $z<a+\delta/2$. For a contribution with $k\ge 2$, \eqref{eq:17} implies that each $d(y_i)<a$ if $\binom K2 t<\delta/2$. Indeed each of the other deficits is at least $\delta$. Hence all these deficits belong to $\mathcal P$ almost everywhere, since the pooled one-outsider measures are positive sums. All higher terms in the new interval $(-\infty,a+\delta/2)$, which includes $a$, are supported within $\binom K2 t$ of a fixed finite set of sums of elements of $\mathcal P$.

A smooth test with compact support in the new interval away from the finite set thus annihilates $\Delta\nu_1$ for small enough $t$. This signed measure is therefore supported on that finite set in the interval. To remove an atom, use a smooth test equal to one near it, zero near the other sums, and compactly supported inside the interval. For small enough $t$ all positive-order derivatives of the test vanish on the relevant higher supports. The mass at the atom is zero. This proves the induction. Stop as soon as $a>1$. If the target set is empty the same proof shows there are no outsiders of positive mass. Otherwise every competitor deficit belongs to $\mathcal P$ almost surely.

We now show $h_y(x)=d(y)$ almost everywhere for every maximum clique. Process $c\in\mathcal P$ in increasing order and assume this is proved for smaller values. In \eqref{eq:14} integrate twice, using the agreement of orders zero and one. Choose a small open neighborhood of $2c$ contained in $(-\infty,4)$ which excludes all distinct sums \textbf{other than} $2c$ of at most $K$ elements of $\mathcal P$, with positive distance from them. By \eqref{eq:17}, for sufficiently small $t$ any contributing tuple there must have sum $2c$, and every tuple of sum $2c$ contributes there.

If $k\ge 3$, at most one deficit of such a tuple can be at least $c$. All the other $h_{y_i}$ are constant on the square by induction. Averaging the one possibly variable factor in \eqref{eq:11} gives exactly
\[
b_k=\prod_{i=1}^k(1-t d(y_i)).
\]
Thus the higher measures in this neighborhood have finite support. Their derivatives after two integrations all still have positive order. A measure equal to a sum of such derivatives of finitely many point masses must vanish. Test away from the points and then by functions constant near each point separately. Consequently $\nu_{2,t}$ agrees in the neighborhood.

For a pair of deficit sum $2c$, the exact expression is
\begin{equation}\label{eq:18}
b_2=1-2ct+t^2\E_A[h_{y_1}h_{y_2}].
\end{equation}
On the target side the final coefficient is $d(y_1)d(y_2)\le c^2$. Positivity of every family coefficient and $P_2\ge 1-t>0$ now forces, on each competing square, for almost every pair with both deficits equal to $c$,
\begin{equation}\label{eq:19}
\E_A[(h_{y_1}-c)(h_{y_2}-c)]\le 0.
\end{equation}
For every measurable $E\subset\{y\notin A:d(y)=c\}$, integrating \eqref{eq:19} over $E^2$ gives
\[
0\ge \E_A\left(\int_E(h_y-c)\,d\mu(y)\right)^2\ge 0.
\]
The centered kernel therefore integrates to zero on all rectangles in this portion of $A\times A^c$ and vanishes almost everywhere there. This closes the induction. Inside $A$ the kernel is already constant.
\end{proof}

The local argument is why equality of averages can give a whole block. In particular, if two different pairs have the same sum of deficits, no division by a difference of those sums is justified. The extremal product inequality at $2c$ handles precisely this collision.

\begin{lemma}\label{lem:9}
Delete one maximum clique, keeping one copy of the remaining system for \textbf{each} choice of clique, weighted by its parent's coefficient. Give each remaining vertex the new color $d(y)\in\mathcal P$. The sums of all the observations \eqref{eq:4} still agree after multiplying the remaining measures by any positive factor $u_{d(y)}$ depending on this color.
\end{lemma}

\begin{proof}
Fix an arbitrary integer $k\ge 1$ and take $L>k+1$, $K\ge k$ in \eqref{eq:14}. On both sides all the rates now come from products $\prod(1-t d_i)$. For the finitely many histograms with at most $K$ entries these are distinct polynomials for distinct histograms, since their real roots and multiplicities specify every positive $d_i$ and its count. At sufficiently small positive $t$ the values are distinct as well. In \eqref{eq:14} point masses and their derivatives of the finitely many orders are independent, by prescribing the derivatives of a smooth test at each distinct point. Every $k$-outsider histogram lies inside the interval since $z\le k$ by \eqref{eq:17}. Its integrated $P_k$ weight therefore agrees. This holds for all sufficiently small positive $t$. For each histogram the weight is a polynomial in $t$, hence agrees identically. Multiply by $\prod u_{d_i}$ and sum. For $k=0$ use equality of $q$. Recenter \eqref{eq:4} whenever desired.
\end{proof}

\section{Iteration with ties and colors}\label{sec:7}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
Start with one target and one competitor. Give each coefficient one and use \eqref{eq:4}. Work in the orientation satisfying \eqref{eq:1}. At depth $j$, retain a finite family on each side consisting of the histories that have survived the previous choices. A point still present carries $j$ colors, one from each previously removed block, with finite alphabets $\mathcal P_i$. The base measures are the original measures on the remaining sets. Our identities at this stage hold for every $n$ and for all measures tilted by
\begin{equation}\label{eq:20}
F_z(y)=\prod_{i=1}^j z_{i,d_i(y)},\qquad z_{i,c}>0.
\end{equation}
There is \textbf{no normalization} of these measures. Each target history is a union of the remaining steps with each of its colors constant on each step. The multiset of target pairs (diagonal, original mass) remaining is the same in all surviving target histories. These statements hold at depth zero with empty products.

If target steps remain, let $R$ be their largest diagonal. This exists also in the countable case by the hypothesis on larger predecessors. Every remaining entry in the target is at most $R$. By \eqref{eq:1} a positive $R$-clique must lie within a single step of diagonal $R$. For each positive tilt, every clique of maximal mass across the family is therefore such a whole step. There are finitely many of them by summability in each of the finitely many histories. They satisfy Section~\ref{sec:4} because each has a finite incident palette and all its cross entries to remaining steps are strictly below $R$.

The target maximum mass is the maximum of finitely many distinct monomials
\begin{equation}\label{eq:21}
M(z)=a\prod_i z_{i,c_i}.
\end{equation}
Indeed, for each color tuple only the largest base mass $a$ among eligible steps matters, and this mass is attained. Choose an open box of tilts arbitrarily near the all-ones vector on which a single distinct monomial wins, retaining \textbf{every occurrence} of it. One can choose a winner with largest original mass among the steps of diagonal $R$. Strictly smaller monomials at the all-ones vector remain smaller nearby, and distinct monomials cannot tie throughout an open set. With no variables take the winning mass itself.

For every tilt in this box the competing maximum equals $M(z)$ by Lemma~\ref{lem:5}. For a fixed $R$-clique $A$ in any competing member the difference
\[
M(z)-\int_A F_z\,d\mu
\]
is nonnegative throughout the box and affine in each variable separately. If it vanishes at an interior point, its integral average on a smaller box centered there is zero, by successive averaging in the individual variables. It then vanishes identically by continuity and polynomial identity. Comparing monomials shows that $A$ has base mass $a$ and the single specified color tuple almost everywhere. In particular the list of attaining sets is fixed throughout the box, on both sides. All comparisons of sets use the same null sets since the tilt is positive.

Apply Lemmas~\ref{lem:6}--\ref{lem:9}. Each winning clique of a competitor consists of identical rows, and its outgoing color is independent of the tilt because the row profile on the clique is constant almost everywhere for almost every outside point. Equivalently, on the monochromatic clique the factor in \eqref{eq:20} is constant. Keep one child for each such clique in each winning member, with its previous coefficient. Members lacking a winning clique supply no child. The children have equal summed observations on both sides, with the old tilts in the box and an arbitrary positive variable for each new color. For each fixed $n,t$ this is a polynomial identity in the tilt variables. It holds for all positive tilts by continuation. Thus \eqref{eq:20} holds at depth $j+1$. The target histories each lost the same pair $(R,a)$ and retain the same multiset of remaining pairs.

At every depth the chosen monomial fixes the removed block's base mass and its entire tuple of earlier colors, and $R$ fixes its internal value. In particular if blocks $i<j$ were removed with respective diagonal values $R_i,R_j$, the rectangle between them has value $R_i-d_i(j)$, read from the tuple of block $j$. The assertion holds equally in every surviving history, including on the competitor side. This is the reason separate variables for each color suffice. There is no assumption that marginal color distributions alone specify a joint distribution.

If the target runs out of steps, equality at $n=1$ with unit tilts implies zero remaining mass in every surviving competing history, by positivity. There is at least one such history by the $n=0$ identity. Choose any full surviving history on each side.

In the infinite case the order of removal is by decreasing diagonal and then decreasing base mass within a diagonal. Every particular step has finitely many predecessors, including possible ties, by the hypotheses and finite total mass. Every finite depth has surviving histories on both sides. The trees are finitely branching, so by choosing successively a child with unbounded descendant depth we obtain an infinite branch on each side. The removed masses sum to one on the target branch, hence also on the competitor branch. All the asserted rectangle equalities hold simultaneously up to a countable union of null sets. The partitions match, proving Theorem~\ref{thm:2}.
\end{proof}

\section{A continuous class and a sharp limit on precision}\label{sec:8}

This section gives a second way to see what the ordinary counts retain. It applies even when no positive-mass block exists.

\begin{theorem}\label{thm:10}
A graphon of the form
\begin{equation}\label{eq:22}
W(x,y)=p+\lambda f(x)f(y),\qquad \int f=0,\qquad \int f^2=1,
\end{equation}
is size-forced among arbitrary graphons. If $\lambda\ne 0$, its edge-count laws recover $\lambda$ exactly and the distribution of $f$ up to replacing $f$ by $-f$. For a regular two-step target, the two distributions at sizes $4$ and $5$ already suffice.
\end{theorem}

\begin{proof}
The function $f$ is essentially bounded when $\lambda\ne 0$, since the kernel is bounded and $|f|$ is bounded below by some positive constant on a set of positive measure. We give the proof in a way that also handles the last, finite assertion.

The edge mean determines $p$. For any competing graphon $U$ put $V=U-p$. The coefficient of $t^e$ in \eqref{eq:4} at $R=p$ is available from the edge-count distribution. It equals
\begin{equation}\label{eq:23}
\sum_{v\le 2e}\binom nv A_{v,e}(V),\qquad
A_{v,e}(V)=\sum_F \int\prod_{ij\in E(F)} V(x_i,x_j)\,\prod_i dx_i,
\end{equation}
where $F$ runs over simple labeled graphs on $[v]$ with $e$ edges and no isolated vertices. The formula follows by direct expansion. The order-two coefficient equals $3\binom n3\int(\int V(x,y)\,dy)^2\,dx$ because two disjoint edges give zero. Its vanishing forces regularity. Henceforth any graph with a leaf gives zero by integrating at the leaf. At order four only four-cycles are possible among surviving graphs, giving $3\binom n4\tr V^4$. At order five the possibilities are the five-edge graph on four vertices and the five-cycle, so sizes four and five separate their contributions. Here $\tr V^k$ denotes the trace of the $k$th power of the kernel integral operator. The cycle formula follows by kernel composition and the Hilbert--Schmidt inner product.

Write $\lambda_i$ for the eigenvalues of this compact self-adjoint operator. The two cycle traces must be $\lambda^4,\lambda^5$ respectively. If $\lambda=0$ the fourth trace forces $V=0$. Otherwise
\[
\left|\sum_i\lambda_i^5\right|\le\sum_i|\lambda_i|^5\le\left(\sum_i\lambda_i^4\right)^{5/4}
\]
is an equality. The last inequality is strict with two or more nonzero terms. Thus $V=\lambda g\otimes g$ with $g$ centered and normalized as in \eqref{eq:22}, by the spectral theorem. The fifth trace fixes the sign of $\lambda$.

Now use all sizes to recover \eqref{eq:23} by binomial inversion. Each graph contributes $\lambda^e\prod_i m_{\deg i}$, where $m_j=\int g^j$. We recover these moments recursively starting with $m_1=0,m_2=1$. At step $d\ge 3$ use $v=d+1$ so no degree exceeds $d$. Subtract graphs of maximum degree below $d$.
\begin{itemize}
\item For even $d$ use $2e=3d$. A surviving graph containing degree $d$ has remaining degrees all two. It exists by adjoining a universal vertex to a perfect matching on $d$ vertices. We recover $m_d$.
\item For odd $d$ let $h$ be the first odd index below $d$ with $m_h\ne 0$, or put $h=d$ if none has occurred. Use $2e=3d+h-2$. In a nonzero product containing degree $d$, another odd degree at least $h$ is required by parity. Every other degree is at least two, so the sequence must be $d,h,2,\ldots,2$. It is realized by adding to a universal vertex the edges of a star of $h-1$ leaves on $h$ of the other vertices, then a matching on the remaining $d-h$ vertices. The coefficient therefore gives $m_d m_h$, or $m_d^2$ if $h=d$.
\end{itemize}
At the first nonzero odd moment choose one common sign. All later moments are then fixed. Boundedness and polynomial approximation recover the law of $g$. Equality of this law up to sign gives all finite graph sample laws by \eqref{eq:22}.

For the last assertion a nonconstant regular two-step kernel has centered rank one because its range consists of step functions and it kills constants. The five-edge graph on four vertices gives $m_3^2$ by its degrees $3,3,2,2$. At order six on five vertices subtract five copies of the four-vertex coefficient. With all degrees at least two the remaining degree lists are $4,2,2,2,2$ and $3,3,2,2,2$. The former occurs, so this gives $m_4$. For a centered normalized two-valued variable,
\[
\E(g^2-m_3g-1)^2=m_4-m_3^2-1=0.
\]
Indeed its square lies in the span of $1,g$ with exactly those coefficients. The same identity is now forced on the competitor, which must be supported on the two roots. Centering fixes their probabilities and the sign convention is immaterial.
\end{proof}

\begin{proposition}\label{prop:11}
For every even $d\ge 4$ there are two regular graphons of form \eqref{eq:22} whose edge-count laws agree through size $d$ and first differ at size $d+1$. Their scalar difference in \eqref{eq:3} has exponent exactly
\begin{equation}\label{eq:24}
d+1-\tfrac32\tau d.
\end{equation}
Thus there is no fixed inverse power which separates all pairs in Theorem~\ref{thm:3}, even within this class of finite step examples.
\end{proposition}

\begin{proof}
Take $J$ binomial with parameters $d,1/2$ conditioned on even parity in one model and odd parity in the other. Let $f=(2J-d)/\sqrt d$ on the corresponding finite probability space. The difference of their probability generating polynomials is $2^{1-d}(1-z)^d$. Thus moments through order $d-1$ agree with each other and with the unconditional moments. In particular $f$ is centered and normalized. The difference at order $d$ is
\[
\Delta m_d=2d!/d^{d/2}.
\]
Use $p=1/2$ and $\lambda=1/(4d)$, so all entries are in $[1/4,3/4]$. In the centered expansion \eqref{eq:23} a differing product requires degree at least $d$ and no degree below two. Hence $v\ge d+1$ and $2e\ge d+2(v-1)$, with the first possible pair $v=d+1,e=3d/2$. Exactly the universal-vertex-plus-matching terms contribute there, and the difference is nonzero. This also proves agreement through size $d$.

For \eqref{eq:2} put $u=n^{-\tau}$. Factor out $(1-up)^{\binom n2}=1+o(1)$ and expand the remaining product at $t=-u/(1-up)$ in the centered kernel. The tail has the same bound as in Theorem~\ref{thm:3} with an absolute constant inside the power. The inequality $v\le e-d/2+1$ makes the first feasible pair uniquely dominant, giving \eqref{eq:24}. For even parity minus odd parity, the leading coefficient is $2(d-1)!!(-\lambda)^{3d/2}/d^{d/2}$, since the number of labeled apex-plus-matching graphs is $(d+1)(d-1)!!$.
\end{proof}

\section{A rational statistic and finite noise certificates}\label{sec:9}

For exact computations one can avoid irrational powers. For $n\ge 2$ set
\begin{equation}\label{eq:25}
L_n=\lceil\log_2 n\rceil,\quad u_n=\frac{1}{n^3 L_n},\qquad
q_n(W)=\E(1-u_n)^{X_n(W)}.
\end{equation}

\begin{theorem}\label{thm:12}
Theorem~\ref{thm:3} holds for \eqref{eq:25} with leading term $c\,n^{v-3r}L_n^{-r}$ in place of \eqref{eq:3}. For any size-forced target $W$, any fixed $\epsilon>0$ and any unbounded set $\mathcal N$ of integers at least two, there exist a finite $F\subset\mathcal N$ and a rational $\rho>0$ such that
\begin{equation}\label{eq:26}
\max_{n\in F}|q_n(W)-q_n(U)|\le\rho \quad\Longrightarrow\quad \delta_\square(W,U)<\epsilon
\end{equation}
for \textbf{every} graphon $U$. For rational finite step targets known to be size-forced, rational $\epsilon>0$ and enumerable $\mathcal N$, one can find such $F,\rho$ by a terminating rational search. No practical bound on its running time is claimed.
\end{theorem}

\begin{proof}
In Theorem~\ref{thm:3} order the surviving polynomial differences lexicographically by $(3r-v,r)$, starting with the smallest pair. This selects a single term. Every higher order in the first component is suppressed by an inverse power of $n$ and ties are resolved by $L_n$. The tail starting with $J$ is $O_J((nL_n)^{-J})$. Since $3r-v\ge r$, only finitely many terms compete before any fixed threshold. This proves the first assertion.

We use the classical compactness of graphons up to cut distance zero and equivalence of zero cut distance and equality of all sample laws~\cite{Lov12,DJ08}. Recall that the cut norm is the supremum of the absolute integral on measurable rectangles, and cut distance takes the infimum of this norm after putting the two kernels on a common probability space by measure-preserving maps. The scalar is uniformly continuous in a particularly direct way:
\begin{equation}\label{eq:27}
|q_n(W)-q_n(U)|\le\binom n2 u_n\,\delta_\square(W,U)\le\delta_\square(W,U).
\end{equation}
Indeed expand by replacing one factor at a time in $\int\prod_{i<j}(1-u_n W_{ij})$. With all other vertices fixed, the untouched factors separate into a constant and two functions of the two remaining vertices, all in $[0,1]$. Write each function as an integral of its superlevel indicators and apply the cut bound. Take the infimum over couplings.

If \eqref{eq:26} failed, a compactness subsequence matching increasingly many of the tests with errors tending to zero would have a limit at distance at least $\epsilon$ matching every test. This contradicts size forcing and the first assertion.

Here are details making the search effective. Construct finite rational $s$-nets of all graphons for rational $0<s<1$. Start with the one-cell partition and the conditional average on rectangles of the partition. If the cut error exceeds $s/3$, split by both sides of a witnessing rectangle. The squared $L^2$ norm of the conditional average increases by more than $(s/3)^2$ by orthogonal projection and Cauchy--Schwarz against that rectangle. The norm squared is at most one. Thus $B=4^{\lceil 9/s^2\rceil}$ cells suffice. Round probabilities to a grid of denominator $Q>3(B+1)/s$ and round the masses summing to one with each error at most $1/Q$ by distributing the missing units to largest fractional parts. Couple the unchanged masses identically. The probability that at least one of two endpoints changes type is at most $B/Q$ by the union bound. The cut error is at most the $L^1$ error, hence below $s$ including the approximation step. Enumerate all these grids, allowing zero-mass cells.

At stage $j$ take the first $j$ distinct allowed sizes, $s=2^{-j}<\epsilon/2$, and the corresponding net. Keep every net member whose scalar errors on these sizes are at most $2s$. Look for rational couplings placing every retained member at cut norm strictly below $\epsilon/2$ from the target. For a finite pair the coupling is a table with prescribed row and column sums. The cut norm of the coupled step difference is a finite maximum over unions of cells on each axis, by separate linearity. The cut norm in this representation is continuous in the table entries, being the maximum of finitely many absolute quadratic polynomials. Rational couplings are dense in this rational polytope, so every strict upper bound has a rational witness. Dovetail searches over stages. For all sufficiently large $j$, the prefix contains a witnessing set for tolerance $\epsilon/3$ and $2s$ is below its error threshold. Thus every retained member has a coupling witness. In a successful stage, any candidate matching to within $s$ is within $s$ of a retained member by \eqref{eq:27}, giving \eqref{eq:26} with $\rho=s$. All tests on the grids use rational arithmetic.
\end{proof}

The finite list in \eqref{eq:26} depends on the target and tolerance. This is distinct from forcing by an exact fixed finite list. In particular no claim of finite forcing is made for all non-step examples. Theorem~\ref{thm:12} concerns finitely many observations with controlled errors. Theorem~\ref{thm:3} concerns infinite sequences of exact expectations or asymptotically decreasing errors. Neither yields a uniform polynomial sample cost for statistical estimation.

\section{Verification and scope}\label{sec:10}

An accompanying standard-library Python verification suite recomputes finite certificates from scratch. It checks the partition identity against independent enumeration, the distributional signs and factorials on monomials, the deficit bounds and collisions, competing profiles with the same means, the color iteration in a tied example, centered spectral coefficients, and pairs in Proposition~\ref{prop:11}, as well as the rational scalar and cut bound on explicit finite examples. These checks are independent of the limiting argument in the sense that deleting all computations leaves the proofs unchanged. Finite tests cannot verify the entropy limit or establish historical priority.

\paragraph{Scope.} The comparison graphon is arbitrary, but the identified target must satisfy the hypotheses of the relevant theorem. No inference to the edge-count question for all graphons is made.

\vspace{1.2em}
\noindent\rule{\textwidth}{0.4pt}
\vspace{0.3em}
\noindent{\small\textbf{AI Assistance Disclosure.} OpenAI Astra~6.3 and Google Gemini were used as research and editorial assistants during the development, mathematical verification, and manuscript preparation of this work. All mathematical claims, proofs, and final text were reviewed by the author.}

\end{document}